\documentclass[10pt,a4paper]{article}
\usepackage[margin=24mm,top=25mm,bottom=24mm,headheight=16pt]{geometry}
\usepackage{amsmath,amssymb,booktabs,tabularx,graphicx,fancyhdr,xcolor}
\usepackage{needspace}
\newcommand{\done}{\unskip\nobreak\hfill\(\square\)}
\definecolor{ink}{HTML}{174958}
\usepackage[colorlinks,urlcolor=ink,linkcolor=ink,pdfauthor={Ayu Tukimiya},pdftitle={Low-Degree Elimination Using Perfect Pairings in Gorenstein Rings and Its Applications to Computer Vision}]{hyperref}
\begin{document}\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Low-Degree Elimination Using\\[3pt]Perfect Pairings in Gorenstein Rings\\[3pt]and Its Applications to Computer Vision\par}
\vspace{10pt}{\large Ayu Tukimiya}
\end{center}
\begin{quotation}\small\noindent\textbf{Abstract.} We propose a method for reducing the cost of polynomial elimination by lowering the degree by one. We use a smaller elimination matrix and recover the missing rows of the multiplication matrices from commutativity. A perfect pairing in a Gorenstein ring gives a sufficient condition for recovery. We apply the method to two problems in computer vision. For six lines in nine views, assuming 114 distinct generic solutions, we lower the degree from seven to six and reduce candidate generation time by about 66\% on three synthetic instances. For the perspective-three-point problem (P3P), a suitable coordinate chart allows quadratic elimination in place of cubic elimination.\end{quotation}
\section*{\color{ink}1\quad Introduction}

Suppose the coordinate ring of a finite set of points first admits a full basis of polynomial representatives at degree $d$. Multiplying basis elements by coordinates takes us to degree $d+1$, although we already know the products of lower-degree elements. Can we determine the remaining products from degree-$d$ data alone? To recover the points it suffices to determine multiplication by a single linear form that takes distinct values at the points. Its eigenvectors then give all coordinates.

\subsection*{1.1\quad From normal forms to partial multiplication matrices}

The truncated normal form method of Mourrain, Telen and Van Barel [1, Theorem 4] considers a subspace whose variable multiples lie in the computational space. If its normal forms span the quotient algebra, a basis and its variable multiples yield the multiplication matrices. For all monomials up to degree $d$, this subspace consists of polynomials of degree at most $d-1$. If the algebra has dimension $n$ and the image of the subspace has dimension $n-m$ with $m>0$, this basis selection fails. Theorem 5 of [1] also treats extraction of partial solutions. We ask how much of the action on the entire $n$-dimensional space, including the $m$ missing directions, can be determined at the same degree.

Mourrain and Trébuchet [2, Theorem 3.2] use consistency of the order of multiplication and reduction to construct normal forms. Kreuzer and Robbiano [3, Sections 3--4] define the border basis scheme through commutativity and study redundancies among its equations. We likewise exchange the order of multiplication. Fixing the lower-degree products first allows us to retain just the part of each commutator that contains no products of unknown rows.

\subsection*{1.2\quad Which blocks are known?}

Koiran [4, Theorems 1 and 7] studies commuting extensions of a tuple of square matrices prescribed as the upper-left blocks. A key step identifies the images of the upper-right blocks from the images of commutators of the upper-left blocks. In low-degree elimination the kernel also supplies the upper-right blocks. The known top rows therefore give a linear system with the same coefficient matrix for every column. Section 2 compares the two constructions in common notation.
\needspace{13\baselineskip}
\subsection*{1.3\quad Main results}

Part I determines which multiplication operators can be recovered from a prescribed set of variable pairs (Theorem 1). With all pairs and a standard grading, minimal relations count the degrees of freedom per column (Theorem 2). For monomial ideals, connected components give the count for any choice of pairs (Proposition 3).

Part II proves that the observed coordinates and an enlarged ring give the same products in the degrees needed for six-line reconstruction (Theorem 4). In the perspective-three-point problem (P3P), the determinant of a perfect pairing detects a solution on the chart boundary (Proposition 5). For five-point relative pose, we explain why completion fails even when the evaluation rank reaches the number of solutions (Proposition 6). We then determine the local and global minima for the number of standard cubics and classify all four-equation subsets (Theorems 7 and 8).

\needspace{15\baselineskip}
\section*{\color{ink}\Large Part I\quad General theory}

\section*{\color{ink}2\quad Known products and commuting completions}

\begin{center}\small\renewcommand{\arraystretch}{1.18}\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\linewidth}{@{}lX@{}}\toprule
Symbol & Meaning\\
\midrule
$S,\ \ell,\ B=S/\ell S$ & Graded ring, regular linear form, Artinian reduction\\
$d,\ n,\ m$ & Top degree of $B$, stable dimension, $\dim B_d$\\
$E,\ a,\ D_s$ & $S_d^*$ and the transposes of multiplication by $\ell$ and $s$\\
$T_s,\ U,\ P_s$ & Transpose of multiplication by $s/\ell$, basis map for $\ker a$, and $D_sU$\\
$x_i,\ H$ & Chosen linear forms and the set of index pairs used\\
\bottomrule\end{tabularx}\end{center}

Matrices act on columns. We write $^*$ for the linear dual and $^\top$ for the transpose. In geometric statements, “general” means on a nonempty Zariski open set in characteristic zero. The linear algebra in Sections 2--4 works over any field $k$.

\subsection*{2.1\quad What remains one degree lower?}

Let $S$ be a nonnegatively graded commutative ring with $S_0=k$ and finite-dimensional graded pieces. Assume that $\ell\in S_1$ is a nonzerodivisor and that $B=S/\ell S$ is finite-dimensional of top degree $d\ge1$. We allow generators of degree greater than one. The exact sequence
\[
0\longrightarrow S_{j-1}\xrightarrow{\ \ell\ }S_j\longrightarrow B_j\longrightarrow0
\]
shows that multiplication by $\ell$ is an isomorphism for $j>d$. Thus $f\mapsto f/\ell^d$ identifies $S_d$ with the dehomogenized algebra $\mathcal A=(S[\ell^{-1}])_0$. Every fraction has a representative with denominator $\ell^d$, and regularity gives injectivity. Writing $n=\dim\mathcal A$ and $m=\dim B_d$, we have $\dim S_{d-1}=n-m$.

On $E=S_d^*$ let $T_s$ be the transpose of multiplication by $s/\ell$ on $\mathcal A$. Define
\[
D_s=(S_{d-1}\xrightarrow{\ s\ }S_d)^*,\qquad a=D_\ell
\]
Then $a$ is surjective with $\ker a=B_d^*$. Since multiplying $\ell f$ by $s/\ell$ gives $sf$, we have
\[
aT_s=D_s,\qquad T_\ell=I,\qquad [T_s,T_t]=0. \tag{1}
\]
where $[M,N]=MN-NM$. This construction guarantees the existence of a commuting solution. When starting from an elimination matrix, one must verify separately that its right kernel represents $E$ and that row extraction represents these transposed products. A common injective embedding of $S_{d-1}^*$ into a larger row space preserves the equations.

Choose a right inverse $\sigma$ on the image of $a$. Set $G_i=\sigma D_{x_i}$ and let $U:k^m\hookrightarrow E$ identify $k^m$ with $\ker a$. Abbreviating $D_i=D_{x_i}$ and $T_i=T_{x_i}$, we obtain
\[
T_i=G_i+UV_i,\qquad V_i\in k^{m\times n}. \tag{2}
\]
In a basis in which $a$ extracts the first $n-m$ rows, the last $m$ rows are unknown.

\subsection*{2.2\quad Theorem 1. Projected commutators and identifiable forms}

Choose $e$ linear forms and a set $H$ of pairs of distinct indices. Orient each pair once. Put $P_i=D_iU$ and define the coefficient map shared by all columns by
\[
L_H:(k^m)^e\longrightarrow (S_{d-1}^*)^{|H|},\qquad
(v_i)_i\longmapsto(P_i v_j-P_j v_i)_{ij\in H}
\]
The projected system is
\[
P_iV_j-P_jV_i=D_jG_i-D_iG_j\qquad(ij\in H). \tag{3}
\]
This system uniquely determines all $T_i$ if and only if $\operatorname{rank}L_H=em$. More generally, for $r=\sum_i c_ix_i$, the necessary and sufficient condition for the system to determine $T_r$ is
\[
\ker L_H\subseteq\ker C_c,\qquad C_c((v_i)_i)=\sum_i c_iv_i. \tag{4}
\]

\textit{Proof.} Substituting (2) into $a[T_i,T_j]=D_iT_j-D_jT_i$ gives (3). Products of unknowns vanish because $aU=0$. Equation (1) provides a solution. Differences from it range independently over $\ker L_H$ in each column. Since $U$ is injective, the corresponding difference in $T_r$ always vanishes precisely under (4). Changing $\sigma$ changes the particular solution, and changing $U$ changes the basis in the unknowns.\done

Condition (4) concerns identifiability from the projected linear equations alone. A known multiple of $\ell$ contributes the same multiple of the identity. If a kernel remains, full commutativity or additional polynomial relations may further constrain the solutions. Section 4 constructs genuinely distinct commuting completions.

\textbf{Comparison with commuting extensions.} Remove redundant rows, choose bases so that $a=[I\ 0]$, and form $G_i$ by filling the bottom rows with zeros. In block notation,
\[
T_i=\begin{pmatrix}A_i&B_i\\ C_i&F_i\end{pmatrix},
\qquad D_i=[A_i\ B_i],\quad P_i=B_i,\quad V_i=[C_i\ F_i]
\]
Splitting (3) into two column blocks gives
\[
B_iC_j-B_jC_i=-[A_i,A_j],\qquad
B_iF_j-B_jF_i=A_jB_i-A_iB_j .
\]
These are the upper blocks of the commutation equations in [4, Section 3]. When only the $A_i$ are given, the first equation contains products of unknowns $B_iC_j$. Here $B_i=D_iU$ is known, so the two equations have the same coefficient matrix. We can bypass recovery of $B_i$ from the image of $[A_i,A_j]$. Below we interpret these blocks as duals of products in the Artinian reduction.

\textbf{Computation and recovery of points.} Factor $L_H$ once and solve for all $n$ right-hand sides. If the kernel is nonzero, apply (4) to its basis to obtain the space of admissible coefficients. Check the recovered operators against (1) and the known relations. For $n$ distinct geometric points, the evaluation columns normalized by $\ell=1$ form a simultaneous eigenbasis. If admissible forms separate each pair of points, collisions occur on finitely many proper hyperplanes. Over an infinite field a general admissible form then has simple spectrum. For an eigenvector $y$ representing a point $\xi$,
\[
D_i y=(x_i/\ell)(\xi)\,ay,\qquad ay\ne0. \tag{5}
\]
Indeed, $\ell^{d-1}$ evaluates to one. A single separating operator therefore gives all coordinates. A finite field may require a field extension. This argument does not guarantee recovery for multiple points or for covers whose points cannot be separated by linear coordinates.

\subsection*{2.3\quad A sufficient condition from a perfect pairing}

Under the identification of $\ker a$ with $B_d^*$, the map $P_i$ is dual to multiplication by $x_i$ from $B_{d-1}$ to $B_d$. Indeed, $D_iU$ annihilates $\ell S_{d-2}$. With $h=\dim B_{d-1}$, injectivity requires $|H|h\ge em$ and $\bigcap_i\ker P_i=0$. If $P_i,P_j$ are injective and their images intersect trivially, then $P_i v_j=P_j v_i$ forces $v_i=v_j=0$. Pairing $i$ with each remaining index determines all other unknowns.

In particular, if $B$ is graded Artinian Gorenstein, then $m=1$. For any nonzero functional $u$ on its top piece, multiplication induces a perfect pairing
\[
B_1\times B_{d-1}\longrightarrow B_d\xrightarrow{u} k
\]
Hence the kernel of $s\mapsto D_su$ is $k\ell$. Two linear forms independent modulo $\ell$ suffice for the preceding criterion.

\textbf{Relation to moment extensions.} Laurent and Mourrain [5, Theorem 1.4] construct an extension when the moment matrix retains its rank upon enlargement of the monomial set. In computing cactus rank, Bernardi, Jelisiejew and Reig Fité [6, Theorem 5.2] identify the missing Hankel moments with undetermined coefficients of the multiplication tensor of an Artinian Gorenstein algebra. Here the dimensions compared are those of $S_{d-1}$ and $S_d$. We complete operators on $\mathcal A$ and use a perfect pairing on a different algebra, $B=S/\ell S$. In the following example only one factor of $B$ needs a perfect pairing.

\textbf{Several missing rows.} Let $B=C'\otimes D'$, where $C'$ is Artinian Gorenstein of top degree $t\ge1$ and $D'$ is finite-dimensional and graded of top degree $w$. Then $m=\dim D'_w$. Two independent forms in $C'_1$ yield images of the dual multiplication maps equal to two independent lines in $(C'_{t-1})^*$ tensored with $(D'_w)^*$. The direct-sum criterion can thus hold for arbitrary $m$. For example, take
\[
C'=k[p,q]/(p^2,q^2),\qquad D'=k[z_1,\ldots,z_m]/(z_1,\ldots,z_m)^2
\]
These factors arise from the product of $\{0,1\}^2$ with the set consisting of the origin and the $m$ unit vectors. Impose $v^2=\ell v$ for every variable $v$ and $z_i z_j=0$ for distinct indices. Products of standard monomials from the two factors are independent on the points at $\ell=1$. Reduction shows that they form a free basis over $k[\ell]$.

\section*{\color{ink}3\quad Counting degrees of freedom via minimal relations}

Theorem 1 applies once a basis of the kernel has been chosen. We can also read the same count directly from the relations of the ring. Under duality, a row of the commutator system exchanges the first factors in two factorizations of a monomial.

\subsection*{Theorem 2. The obstruction for all pairs}

Write $\epsilon_i$ for the standard basis of $W_0=k^e$. For the set of all pairs write $L=L_H$. Then
\[
\ker L\simeq Q^*,\qquad
Q=\frac{W_0\otimes B_d}
{\langle\epsilon_j\otimes x_i b-\epsilon_i\otimes x_j b
\mid i<j,\ b\in B_{d-1}\rangle}. \tag{6}
\]
Viewing $c$ as an element of $W_0$, condition (4) says that $c\otimes B_d$ maps to zero in $Q$. If $B$ is generated in degree one and the classes of the $x_i$ form a basis of $B_1$, write $B=k[Y_1,\ldots,Y_e]/J$ via $Y_i\mapsto[x_i]$. Then
\[
\dim\ker L=\dim\left(J_{d+1}/\sum_iY_iJ_d\right). \tag{7}
\]
The right-hand side counts minimal homogeneous generators of $J$ of degree $d+1$. Thus the system with all pairs determines a unique completion precisely when there are no new relations in that degree.

\textit{Proof.} By Section 2.3 the image of $L^*$ is the denominator of (6). Finite-dimensional duality gives the kernel formula and the reformulation of (4). Since $B_{d+1}=0$, $Q$ is also the component of internal degree $d+1$ in the first Koszul homology of the $x_i$ on $B$. In the standard graded case first work in the polynomial ring and send $\epsilon_i\otimes f$ to $Y_i f$. Two factorizations with the same monomial image are related by exchanging the first factor. These differences span the kernel. Factoring out $W_0\otimes J_d$ now gives (7), since all forms of degree $d+1$ belong to $J$.\done

Formula (6) allows higher-degree generators. In their presence the polynomial ring on the linear forms need not surject onto $B$, a step used in (7).

\section*{\color{ink}4\quad Several missing rows and nonuniqueness}

\subsection*{4.1\quad Proposition 3. Selecting pairs for monomial ideals}

For border basis schemes, relations between neighboring border terms can reduce the set of defining equations [3, Section 4]. Our unit of removal is a variable pair. Removing a pair drops the entire upper block of its commutator. We ask whether the remaining equations still determine the same completion for the given products.

Under the standard grading hypotheses of Theorem 2, assume that $J$ is monomial. For every degree-$(d+1)$ monomial $M$, perform the following steps.

\begin{enumerate}\item Take the subgraph of $H$ induced by the indices $i$ for which $Y_i\mid M$.
\item Mark vertex $i$ if $M/Y_i\in J$.
\item Count the connected components containing no marked vertex.\end{enumerate}

The sum of these counts over $M$ equals $\dim\ker L_H$. The identifiable forms are spanned by the coordinates whose indices never appear in a component without a mark.

\textit{Proof.} Restrict the relations in (6) to pairs in $H$. Each vertex represents $\epsilon_i\otimes[M/Y_i]$, which vanishes at a marked vertex. An edge $ij$ identifies its endpoints via $b=M/(Y_iY_j)$. If $b\in J$, both endpoints already vanish. No relation connects different $M$, so each component without a mark contributes one dimension. For a fixed standard monomial $f$ of degree $d$, the terms $\epsilon_i\otimes f$ belong to distinct monomials $Y_i f$ and cannot cancel. Apply (4).\done

\subsection*{4.2\quad Point configurations from graphs}

For a simple graph $F$ with at least one edge, take the origin, the unit vectors, and the sums of unit vectors indexed by edges, all at $\ell=1$. The relations $x_i^2=\ell x_i$, the vanishing of nonedge products, and the vanishing of products of three distinct variables reduce every polynomial to a $k[\ell]$-linear combination of $1,x_i,x_ix_j$ with $ij$ an edge. Ordered by support size, the evaluation matrix is a unit triangular inclusion matrix. These monomials therefore form a free basis. After reduction, $d=2$ and $m=|E(F)|$.

For $M=Y_i^2Y_j$ with $ij$ an edge, only $i$ is unmarked, so the pair $ij$ is necessary. Pure cubes contribute nothing. For three distinct variables, a triangle has no marks and leaves one degree of freedom even with all pairs. With two edges, both endpoints connect to the marked center. With one edge, the third vertex must be paired with at least one endpoint. With no edges all vertices are marked. Thus the nullity for all pairs is the number of triangles. For a triangle-free graph, all edges together with the extra condition for every one-edge triple are necessary and sufficient for injectivity. For a complete bipartite graph the edges alone are necessary and sufficient in the given coordinates. The number of missing rows is the product of the two part sizes and can be arbitrarily large.

\subsection*{4.3\quad Two outcomes for the same Hilbert function}

In both examples the indices are $0,1,2,3$, $n=9$, the Hilbert function of $B$ is $(1,4,4)$, and $a$ extracts the first five rows. The last four rows of each matrix are unknown. All six pairs give a $30\times16$ matrix $L$ with four effective rows per pair. Rational arithmetic gives the following results.

\begin{center}\small\renewcommand{\arraystretch}{1.18}\setlength{\tabcolsep}{4pt}
\resizebox{\ifdim\width>\linewidth\linewidth\else\width\fi}{!}{\begin{tabular}{@{}lcccc@{}}\toprule
Edges & Quadratic roots & Rank of $L$ & Nullity & Outcome\\
\midrule
01, 12, 23, 03 & 9 & 16 & 0 & All four matrices agree with evaluation\\
01, 12, 02, 03 & 10 & 15 & 1 & Eight distinct commuting completions\\
\bottomrule\end{tabular}}\end{center}

\textbf{The four-cycle.} No single pair determines the eight unknowns for its two variables, so the direct-sum criterion of Section 2.3 does not apply. Yet $F=K_{2,2}$, and its four edges give injectivity. Of the 64 subsets of pairs, exactly the four containing all four edges gave full rank. Independently solving $T_i\mathcal E=\mathcal E\operatorname{diag}(x_i)$ with the evaluation matrix $\mathcal E$ gave entrywise agreement with (3). The separating form $x_0+2x_1+4x_2+8x_3$ has eigenvalues $0,1,2,3,4,6,8,9,12$.

Here the upper-left blocks have size five and the extension adds four dimensions. The commutator rank $2\cdot4=8$ assumed in [4, Theorem 1] is impossible for five-by-five matrices. Knowing the upper-right blocks permits recovery from four pairs. The difference reflects the data supplied to the two problems.

\textbf{Triangle 012 with edge 03.} The quadrics cut out the eight cube vertices at $x_3=0$ and two points at $x_3=1$. Delete any one cube vertex. On the cube the evaluation columns of the seven multilinear monomials of degree at most two have alternating sum zero, since every term omits a variable. The seven vertices of support size at most two give independent columns, so this is the only relation up to scale. Every coefficient is nonzero, hence any seven columns are independent. The remaining two points are distinguished by $x_3,x_0x_3$. All eight deletions therefore give the same quadratic relations and the same $a,D_i$.

The free component belongs to $Y_0Y_1Y_2$. By (4) only $x_3$ remains identifiable modulo $\ell$. The common matrix $T_3$ has only two eigenvalues, zero and one, and cannot separate the nine points. We verified vanishing of the full commutators for all eight distinct tuples and equality of their fourth matrices. The quadratic data really are ambiguous. A homogenized cubic indicator function for the omitted vertex specifies the deletion. In general the linear kernel alone does not count nonlinear completions.

\needspace{17\baselineskip}
\section*{\color{ink}\Large Part II\quad Applications to computer vision}

Assuming 114 distinct generic solutions, six lines in nine views give $(d,n,m)=(6,114,1)$. The complete intersection of two quadrics in P3P gives $(2,4,1)$. Five-point relative pose gives $(2,10,6)$, and degree-two completion fails.

\section*{\color{ink}5\quad Reconstructing six lines from nine views}

Six labeled, unconstrained world lines are visible in all nine uncalibrated projective cameras. Correspondences are known and we identify reconstructions up to a common projective transformation of the world. Kiehn, Ahlbäck and Kohn [7, supplementary Table 12] report degree 114. Taking the degree as given, we ask whether a degree-six matrix suffices for recovery. We do not reconstruct additional lines or impose positive depth.

We eliminated the cameras, obtained a homogeneous system in seven variables and examined the right kernel of the coefficient matrix $Z_j$ formed by multiplying the equations up to degree $j$. For synthetic instance S1 the full matrices gave the following ranks at a singular value threshold of $10^{-10}$.

\begin{center}\small\renewcommand{\arraystretch}{1.18}\setlength{\tabcolsep}{4pt}
\resizebox{\ifdim\width>\linewidth\linewidth\else\width\fi}{!}{\begin{tabular}{@{}lccc@{}}\toprule
Degree $j$ & Rows $\times$ columns & Numerical rank & Nullity\\
\midrule
5 & 406 \(\times\) 462 & 349 & 113\\
6 & 1344 \(\times\) 924 & 810 & 114\\
7 & 3612 \(\times\) 1716 & 1602 & 114\\
\bottomrule\end{tabular}}\end{center}

In this example, row extraction by a general linear form from degree seven to degree six preserves all 114 directions. Going from six to five loses one. With similar row compression, generating candidates on three synthetic inputs took about 32--34 ms at degree six and 94--98 ms at degree seven. The degree-six solver took 0.72--0.77 s including endpoint checks. We did not measure total time at degree seven (Section 7).

\subsection*{5.1\quad Geometric input and conditional theorem}

Let $A$ be the matrix of image coefficients and $K$ a matrix whose columns form a basis of its kernel.

Choose a basis $b_i,c_i\in k^4$ for world line $i=0,\ldots,5$ and put $p_i=b_i\wedge c_i$. Let $\Gamma$ be the symmetric zero-diagonal matrix with off-diagonal entries $g_{ij}=\det[b_i,c_i,b_j,c_j]$. Set $z=\det[p_0,\ldots,p_5]$ in the bivector basis $01,02,03,12,13,23$. The wedge pairing has determinant $-1$, so $z^2+\det\Gamma=0$. Form the column $W$ of length 16 by listing the edge products $M(g)$ of the 15 perfect matchings $M$ in lexicographic order, followed by $z$.

For image line covectors $h_{vi}$ and camera $C_v$, the constraints $h_{vi}^\top C_v b_i=h_{vi}^\top C_v c_i=0$ give twelve linear equations in twelve unknowns per view. We assume that each determinant is a linear combination of the entries of $W$ and use its coefficients as a row of $A$. The nine views give the system
\[
AW=0,\qquad z^2+\det\Gamma=0. \tag{8}
\]
\textbf{Geometric hypothesis.} For general images, assume that (8) has 114 distinct solutions on the chart $z\prod_{i<j}g_{ij}\ne0$ with $g_{0i}=1$ for $1\le i\le5$ and $g_{12}=1$, and that these solutions correspond bijectively to projective equivalence classes of valid reconstructions. We prove recovery from the degree-six elimination matrix under this hypothesis.

Write $W=KX$, with $X=(X_0,\ldots,X_6)^\top$. To invert the projective coordinates, let $W_{ij,kl}$ denote the matching coordinate completed by pairing the two remaining vertices. For $i=1,2$ and $\{j,k,l\}=\{3,4,5\}$, we have $g_{ij}=W_{ij,kl}/W_{12,kl}$. Compute the common scale $\lambda=W_{13,24}/(g_{13}g_{24})$. For $3\le i<j\le5$ we obtain $g_{ij}=W_{12,ij}/\lambda$, and the volume is the last coordinate divided by $\lambda$. Thus the 114 solutions remain distinct in projective $X$-space.

\textbf{Theorem 4 (degree-six completion for general images).} Assume the determinant representation and geometric hypothesis above. Use all rows obtained from the ten cubics and eighteen quartics of Section 5.4. In exact arithmetic the right kernels of $Z_5$ and $Z_6$ have dimensions 113 and 114, respectively, and each is spanned by the evaluation columns of the 114 points. If $\ell$ is nonzero at every point, then $a=D_\ell$ has rank 113 and every nonzero $u\in\ker a$ satisfies
\[
\operatorname{rank}[D_{X_0}u\ \cdots\ D_{X_6}u]=6,\qquad
\ker[D_{X_0}u\ \cdots\ D_{X_6}u]=k\ell \tag{9}
\]
Here we identify a form with its coefficient column. For general $r$, we can complete $T_r$ and recover all points from degree six alone.

We first determine the dimensions and products in the ring, then identify them in the elimination matrices. Section 6 completes the proof by applying Theorem 1.

\subsection*{5.2\quad Why use a ring with a nonstandard grading?}

In fifteen independent edge variables, let $C_j$ have as basis the monomials for which the incident exponents sum to $j$ at every vertex. Put $C=\bigoplus C_j$ and define
\[
R=C[z]/(z^2+\det\Gamma),\quad \deg z=1,\quad
S=R/(AW),\quad B=S/\ell S
\]
We have $R_j=C_j\oplus zC_{j-1}$. The entries of $W$ form a basis of $R_1$. In degree two, however, the edge product of two disjoint triangles cannot be factored into two matchings. Write $\tau$ for any of the ten such products. Retaining these elements gives access to the following duality.

\textbf{Gorenstein property.} The exponent semigroup consists of all lattice points in the intersection of the equal-degree subspace with the nonnegative orthant and is saturated. A row relation for the unsigned incidence matrix would have coefficients summing to zero on every vertex pair, so the equal-degree conditions impose five independent equations. The all-ones vector is strictly positive. Thus the dimension is $15-5=10$, and the interior lattice points relative to the span are the translate of the semigroup by that vector. Apply Hochster's Cohen--Macaulay theorem and the Danilov--Stanley description of the canonical module. The translating vector has common degree five, so $\omega_C=C(-5)$. Adjoining a degree-one variable and quotienting by a monic quadratic nonzerodivisor gives $\dim R=10$ and $\omega_R=R(-4)$.

\textbf{Regular sequence.} First, $R_1$ has no base point on $\operatorname{Proj}R$. An even-regular multigraph decomposes into 2-factors. Orient an Euler circuit in each component, split vertices into incoming and outgoing copies, and successively remove perfect matchings from the resulting regular bipartite graph. On six vertices a 2-factor with only even cycles splits into two matchings. The remaining possibility is a pair of triangles. For distinct $\tau,\tau'$, the product $\tau\tau'$ splits into four matchings, as checked by enumerating all 45 pairs. Collecting the decomposable terms and $z^2$ into $H_0$, the Gram relation becomes
\[
H_0+4\sum_\tau\tau=0. \tag{10}
\]
Each triangle has two orientations, giving coefficient $+4$. Modulo the ideal generated by $R_1$, multiplying (10) by $\tau$ yields $\tau^2=0$. Squaring an odd-degree edge monomial gives even degree, so the radical contains every positive-degree element.

Rows obtained from images span a 16-dimensional space. The determinant of the sixteen rows in Appendix A is 6232 modulo 10009. Thus at each projective point some image row is nonzero. The parameters of each view form an irreducible space, and we may choose successive rows avoiding all current irreducible components. Nine such rows and a general $\ell$ cut out the empty projective scheme. Projectivity makes this condition open. Since $R$ is Cohen--Macaulay, the resulting homogeneous system of parameters is generically a regular sequence. Hence $B$ is Artinian Gorenstein with $\omega_B=B(6)$, top degree six and perfect pairings $B_i\times B_{6-i}\to B_6$.

\textbf{Dimension count.} To count the basis of $C_j$, distribute the residual degree of the first vertex among the other vertices and recurse on those vertices. Multiplying the Hilbert series of $R$ by $(1-t)^9$ and $(1-t)^{10}$ gives the last two rows.

\begin{center}\small\renewcommand{\arraystretch}{1.18}\setlength{\tabcolsep}{4pt}
\resizebox{\ifdim\width>\linewidth\linewidth\else\width\fi}{!}{\begin{tabular}{@{}lccccccc@{}}\toprule
Degree & 0 & 1 & 2 & 3 & 4 & 5 & 6\\
\midrule
$C$ & 1 & 15 & 130 & 760 & 3355 & 12043 & 36935\\
$R$ & 1 & 16 & 145 & 890 & 4115 & 15398 & 48978\\
$S$ & 1 & 7 & 37 & 77 & 107 & 113 & 114\\
$B$ & 1 & 6 & 30 & 40 & 30 & 6 & 1\\
\bottomrule\end{tabular}}\end{center}

In particular, $\dim S_j=114$ for $j\ge6$. These are dimensions in the enlarged ring. Seven variables give only 28 quadratic monomials, whereas $\dim S_2=37$. Likewise $\dim B_2=30>\binom{7}{2}=21$. Thus (7) of Theorem 2 cannot be applied directly to this $B$.

\subsection*{5.3\quad Agreement with the ring of observed coordinates}

Let $S'=k[S_1]\subset S$ be the subring generated by the images of the $X_i$. Two facts connect $Z_j$ with the duality above.

\textbf{First, $S'_j=S_j$ for $j=4,5,6$.} Through degree six, products of matchings and triangle pairs exhaust the edge monomials. We checked this by encoding exponents as hexadecimal digits and comparing the number of distinct products with $\dim C_j$ above. Each digit is at most six. Factorization of products of distinct triangle pairs and (10) reduce $\tau^2$ to terms involving at most one triangle pair. It remains to treat polynomials in $X$ and terms $\tau f(X)$.

Write the matching forms as $L_i(X)=(KX)_i$. For a triangle pair $\tau$, let $I_\tau$ index the six matchings that pair its triangles bijectively. For $i\in I_\tau$, $\tau L_i=N_{\tau i}(X)$ is a product of three matching forms. Pair each crossing edge with the two opposite internal edges. The six forms are independent, with a unique common zero $v_\tau\in\mathbf P^6$, and quadratic evaluation at the ten points is surjective. These open conditions hold for the first nine views in Appendix A. Modulo 10009 the first nine columns of $A$ have determinant 3616, all ten coordinate frames are invertible, and a quadratic evaluation minor is 8588 up to sign.

Fix representatives and choose quadrics $q_\tau$ with $q_\tau(v_\rho)=\delta_{\tau\rho}$. A homogeneous polynomial vanishing at $v_\rho$ belongs to the ideal of its six forms. Thus $\rho q_\tau$ is a quartic in $X$ for $\rho\ne\tau$. Multiplying (10) by $q_\tau$ gives the same conclusion for $\tau q_\tau$. Subtracting $q(v_\tau)q_\tau$ from any quadric $q$ leaves a quadric vanishing at $v_\tau$, so $\tau q$ also reduces. For $j\ge4$ every monomial of $f$ has a quadratic factor. This proves surjectivity in the stated degrees.

\textbf{Second, evaluation on the 114 points is injective on $S_j$.} Each solution of (8) assigns values to the edges and $z$. Products of linear forms separate each projective $X$ from the other 113 points. Hence evaluation is surjective in sufficiently high degree, and the dimension count makes it an isomorphism there. Multiply a lower-degree element with zero evaluations by a power of the regular form chosen above. The result vanishes in high degree, so the original element vanishes. Every $\ell$ nonzero at all points is consequently regular and can be used in Section 5.2.

\textbf{Relation to standard grading.} For $j>6$, induction gives $S_j=\ell S_{j-1}=S'_j$. Thus the standard graded reduction $B'=S'/\ell S'$ agrees with $B$ in degrees $j\ge5$ and in degree one. In particular the products $B_5\to B_6$ used in (6) agree. To use (7), choose six forms complementary to $\ell$ and apply it to $B'$. We need neither a Gorenstein hypothesis on $B'$ nor equality of the rings in every degree.

\subsection*{5.4\quad Matching upper and lower rank bounds}

Group products of matchings by their edge multisets. Differences of two representations of the same product give ten cubics. The space of quadrics vanishing at the ten $v_\tau$ has dimension $28-10=18$. For each basis quadric $q$ and each $\tau$, choose linear forms $b_{\tau i}$ with $q=\sum_{i\in I_\tau}b_{\tau i}L_i$. Equation (10) gives the quartic
\[
q H_0+4\sum_\tau\sum_{i\in I_\tau} b_{\tau i}N_{\tau i}=0 \tag{11}
\]
Multiplying these cubics and quartics by all monomials of complementary degree gives the rows of $Z_j$. There are $\binom{j+6}{6}$ columns and $10\binom{j+3}{6}+18\binom{j+2}{6}$ rows.

Every row vanishes in $S$, so evaluation columns lie in the right kernel. By Section 5.3 they span dimensions 113 and 114 in degrees five and six, bounding the ranks above by $462-113=349$ and $924-114=810$. The following ranks over the finite field for the same nine views give lower bounds for general images.

\begin{center}\small\renewcommand{\arraystretch}{1.18}\setlength{\tabcolsep}{4pt}
\resizebox{\ifdim\width>\linewidth\linewidth\else\width\fi}{!}{\begin{tabular}{@{}lcc@{}}\toprule
Degree & First-factor decomposition & Minimum-norm decomposition\\
\midrule
5 & 349 & 349\\
6 & 810 & 810\\
\bottomrule\end{tabular}}\end{center}

The choices differ in the $b_{\tau i}$ in (11). The first extends the six forms to a coordinate system and extracts the first factor of each ordered quadratic monomial. The second takes a minimum-norm solution for the rank-27 map $D$ from the 42 coefficients of six linear forms to the 28 quadratic coefficients. In nonorthogonal coordinates $K$, put six copies of $(K^\top K)^{-1}$ along the diagonal of the dual metric $J_0$. For a basis matrix $K_0$ of $\ker D$, solve
\[
Db=q,\qquad K_0^\top J_0 b=0
\]
Over the finite field we check these rational equations and invertibility. This representation of the minimum-norm choice in real orthonormal coordinates avoids assuming that the two decompositions always produce the same row space.

Before multiplication by monomials the cubic and quartic matrices have ranks 10 and 18 for both decompositions (Appendix A). Their rows are therefore generically independent in each degree, and QR orthogonalization changes only the row basis.

Fixing successful modular pivots lifts the computation to rational functions with nonvanishing denominators. The corresponding minors are therefore nonzero as rational functions in characteristic zero. Irreducibility of the image space makes these open conditions simultaneous with the earlier ones. The bounds agree, so evaluation columns span both kernels. The 114 columns have exactly one relation in degree five and are independent in degree six. The modular sample certifies nonvanishing of minors. The matching upper bounds require the preceding geometric argument.

\section*{\color{ink}6\quad Recovering the missing row by a perfect pairing}

Let $N$ be the $924\times114$ matrix whose columns form a basis of the right kernel of $Z_6$. Extract from $N$ the rows indexed by $X_i f$ as $f$ runs through the degree-five monomials. The resulting $462\times114$ matrix $D_i$ represents the transpose of $S_5\xrightarrow{X_i}S_6$ on degree-five monomials by Section 5. Multiplication by $\ell$ is injective, so $a$ has rank 113. For $0\ne u\in\ker a=B_6^*$,
\[
D_su=0\iff u(sS_5)=0\iff [s]=0\ \text{in }B_1 .
\]
The last equivalence uses the perfect pairing $B_1\times B_5\to B_6$. Since $\dim B_1=6$, this proves (9). Symmetry of the Hilbert function alone would not establish nondegeneracy.

\subsection*{Recovering a single operator}

For real matrices normalize $u$ to unit length and take the Moore--Penrose inverse $\sigma=a^+$. Choose $r\notin k\ell$ and put
\[
G_i=a^+D_i,\quad F=a^+D_r,\quad p=Fu,\qquad
T_i=G_i+uv_i^\top,\quad T_r=F+uv^\top
\]
Taking the pair $(i,r)$ in (3) and multiplying on the left by $a^+$ gives
\[
(G_i u)v^\top-pv_i^\top=FG_i-G_iF. \tag{12}
\]
This specializes simultaneous completion to one missing row. All $D_i$ have image in $\operatorname{im}a$, where $a^+$ is injective. Thus the $G_i u$ span a six-dimensional space and $p\ne0$. Project away the direction of $p$ by setting
\[
Q_i=G_i u-p\,\frac{p^\top G_i u}{p^\top p}
\]
The $Q_i$ span a five-dimensional space. Multiplying (12) on the left by $Q_i^\top$ and summing eliminates the $v_i$ terms and gives
\[
\boxed{\displaystyle
v^\top=-\frac{\sum_i Q_i^\top(G_iF-FG_i)}
                   {\sum_i Q_i^\top Q_i}}\ . \tag{13}
\]
Both denominators $p^\top p$ and $\sum_i Q_i^\top Q_i$ are positive for real input, even when some solutions are nonreal. For complex orthogonal projection use conjugate transposes in the inner products. To solve (12) algebraically, one needs only a section on the image and a functional annihilating $p$ but nonzero on some $G_i u$.

The condition $r\notin k\ell$ ensures nonzero denominators. Avoiding eigenvalue collisions requires a further choice. A general $r$ avoids the hyperplanes of Section 2.2, so (5) recovers all coordinates. The implementation uses the quantities $(ay)^*D_i y$, where $^*$ here denotes conjugate transpose. Their common factor $\|ay\|^2$ does not change the projective point. The inverse map and geometric hypothesis of Section 5.1 yield valid reconstructions. This proves Theorem 4.\done

\section*{\color{ink}7\quad Numerical evidence for six-line reconstruction}

\subsection*{7.1\quad Comparing candidate generation at the two degrees}

We measured wall time once per input on an Apple M4 with Python 3.15 and single-threaded BLAS. For synthetic samples S1--S3, we seeded NumPy's random generator with $200+i$ for $i=1,2,3$. We drew integer entries of the world-line bases and cameras from $-10$ to $10$ and formed each image line by crossing the two projected points. Ground truth was used only for evaluation.

\begin{center}\small\renewcommand{\arraystretch}{1.18}\setlength{\tabcolsep}{4pt}
\resizebox{\ifdim\width>\linewidth\linewidth\else\width\fi}{!}{\begin{tabular}{@{}lccccc@{}}\toprule
Sample & \shortstack{Degree 6\\candidates (ms)} & \shortstack{Degree 7\\candidates (ms)} & \shortstack{Degree 6 incl.\\conversion (s)} & \shortstack{Degree 6 checks\\and merge (s)} & \shortstack{Degree 6\\total (s)}\\
\midrule
S1 & 33.803 & 98.286 & 0.03409 & 0.68934 & 0.73083\\
S2 & 32.377 & 93.633 & 0.03261 & 0.68251 & 0.72219\\
S3 & 32.539 & 94.890 & 0.03277 & 0.72799 & 0.76787\\
\bottomrule\end{tabular}}\end{center}

Candidate generation includes matrix construction, kernel computation, construction and eigendecomposition of the operator, and coordinate extraction. The column including conversion is cumulative and also covers conversion to $W$ and normalization. The direct total includes construction of the integer matrix $A$ (about 0.006 s), the work through conversion, endpoint checks, retries and merging. We exclude common initialization (0.243 s), saving and evaluation. Degree seven was timed only through candidate generation. We did not compare endpoint counts or total times for that degree.

The fast variant compresses rows by summation in random order, retaining 810 rows at degree six. It uses LU on the first 810 columns, one residual correction and QR to construct the kernel. We retain 113 singular values of $a$ at degree six and 114 at degree seven. The last two singular values for S1 at degree six were $2.5246\times10^{-3}$ and $5.9472\times10^{-10}$. We use 114 to set both the kernel width and the stopping criterion. These runs therefore do not independently establish the degree.

\subsection*{7.2\quad Endpoint checks and comparison with path tracking}

We added two samples R1 and R2 with 114 and 106 real reconstructions, respectively. We used the same endpoint checks for direct elimination and coefficient homotopy. The last column gives the largest projection residual for direct elimination.

\begin{center}\small\renewcommand{\arraystretch}{1.18}\setlength{\tabcolsep}{4pt}
\resizebox{\ifdim\width>\linewidth\linewidth\else\width\fi}{!}{\begin{tabular}{@{}lccccc@{}}\toprule
Input & First $\to$ merged & Real/nonreal & Direct (s) & Tracking + checks (s) & Max. residual\\
\midrule
R1 & 93 \(\to\) 114 & 114/0 & 1.465 & 0.317 + 0.374 & $2.14\times10^{-10}$\\
R2 & 114 \(\to\) 114 & 106/8 & 0.489 & 0.331 + 0.418 & $1.38\times10^{-12}$\\
S1 & 114 \(\to\) 114 & 28/86 & 0.731 & 0.629 + 0.668 & $6.41\times10^{-14}$\\
S2 & 114 \(\to\) 114 & 36/78 & 0.722 & 0.807 + 0.651 & $6.88\times10^{-15}$\\
S3 & 114 \(\to\) 114 & 28/86 & 0.768 & 0.910 + 0.664 & $7.22\times10^{-15}$\\
\bottomrule\end{tabular}}\end{center}

Direct elimination uses only the target images. After inversion it takes up to six least-squares steps to fit the edge products including their common scale. On R1 the fast variant, full SVD, and full SVD after a basis change returned 93, 111, and 113 distinct solutions individually. Merging gave $93\to112\to114$. The exact theorem for all rows does not guarantee first-pass success. We report the maximum of $|h^\top C_v b|/(\|h\|\|C_v b\|)$ over all basis points $b$, computed from the stored double-precision values.

We tracked from R1 to the other four inputs and from R2 back to R1. With rows normalized, the coefficient path was $(1-t)A_0+t\exp(1.17\,\mathrm i)A_1$, with the Gram equation fixed. Tracking times exclude the search for starting solutions, initialization (about 0.009--0.010 s) and construction of the target $A$. All 114 paths reached the target in each run and yielded 114 separated endpoints. In the four runs from R1 every tracked box overlapped a box from direct elimination. Both methods share endpoint checks. Overlap provides a numerical comparison, and we have no proof excluding path jumping.

We used 448-bit interval arithmetic. After Newton refinement, in a box of radius $\rho=2^{-155}$ we verified that the residual premultiplied by an approximate inverse was below $\rho/4$ and the maximum absolute row sum of the derivative of the fixed-point map was below $1/4$. The contraction bound accommodates the factor $\sqrt2$ for complex rectangles. Distinct boxes were separated in at least one coordinate. For nonreal roots at least one imaginary coordinate excluded zero. Using the reconstruction identities and (8), we checked the volume sign, lifting real solutions to real lines, camera recovery by an order-11 minor, camera rank three, image rank two and incidence. An interval containing zero alone cannot prove an identity.

These checks establish existence and separation of individual simple roots. The generic degree does not exclude other charts or positive-dimensional components for special images. Five inputs cannot establish a general success rate, stability guarantee or end-to-end speedup.

\section*{\color{ink}8\quad Recovering P3P depth ratios at degree two}

For six lines, the ring structure establishes nondegeneracy. In P3P the same perfect pairing has a $2\times2$ matrix whose determinant detects whether the chosen chart loses a solution.

\subsection*{8.1\quad Distance equations and elimination degree}

Take rays $q_1=(0,0,1),q_2=(1,0,1),q_3=(0,1,1)$. Up to a common scale the camera coordinates are $u q_1,v q_2,w q_3$. With squared world distances $a_0=d_{12}^2,b_0=d_{13}^2,c_0=d_{23}^2$, eliminating scale gives equations for the projective ratio $[u:v:w]$.
\[
\begin{aligned}
h&=u^2+2v^2-2uv,\\
F&=a_0(u^2+2w^2-2uw)-b_0h=0,\\
G&=a_0(2v^2+2w^2-2vw)-c_0h=0 .
\end{aligned}
\]
The distance equations follow the formulation of Persson and Nordberg [8]. Ding et al.\ [9] treat P3P as the intersection of two conics. We study the quotient algebra of the intersection to decide which depth can serve as denominator for degree-two recovery. For $h\ne0$ the scale is $\pm\sqrt{a_0/h}$. Normalize one coordinate of a real ratio to one. If the other two are positive, the positive branch gives a pose with all points in front of the camera. For congruent ordered noncollinear triangles, two edges and their cross product determine the rotation, and the first point determines the translation.

For two quadrics without a common component, $S=k[u,v,w]/(F,G)$ is a complete intersection with Hilbert series $(1-t^2)^2/(1-t)^3$. The right nullities from degree zero are $1,3,4,4,\ldots$. At degree three, multiplying both equations by each coordinate produces a $6\times10$ matrix. At degree two the original $2\times6$ matrix already gives dimension four, but products from degree one leave one row missing from each operator.

\subsection*{8.2\quad Proposition 5. The completion minor and the chart boundary}

Choose a coordinate $\ell$ and divide the other two by it to obtain $x,y$. Assume that the equations allow elimination of $xy,y^2$ and fix the basis $(1,x,y,x^2)^\top$. Write
\[
xy=\beta x^2+\text{terms of degree at most one},\qquad
y^2=\alpha x^2+\text{terms of degree at most one}.
\]
The coefficient matrix in (3) has rank two if and only if $\alpha-\beta^2\ne0$. Equivalently, the two conics have no common projective point on $\ell=0$. Under these conditions completion uniquely recovers both multiplication matrices.

\textit{Proof.} The first three rows are $D_x,D_y$ and $U$ is the fourth unit vector. In (3) the coefficient matrix is
\[
L=[-D_yU\ \ D_xU]=
\begin{pmatrix}0&0\\-\beta&1\\-\alpha&\beta\end{pmatrix}.
\]
The determinant of the last two rows is $\alpha-\beta^2$. In homogeneous coordinates $[X:Y]$ on the boundary, the equations reduce to $XY=\beta X^2$ and $Y^2=\alpha X^2$. Since $X=0$ is impossible, the only candidate is $[1:\beta]$, which is a common root precisely when $\alpha=\beta^2$.

In the absence of a common boundary point there is no common curve component. Thus $\ell$ is a parameter in the one-dimensional complete intersection $S$ and is regular. Theorem 1 gives existence and uniqueness of the commuting solution. Moreover, $B$ is Artinian Gorenstein with Hilbert function $(1,2,1)$. In the top-degree basis $X^2$ the product $B_1\times B_1\to B_2$ has matrix
\[
\begin{pmatrix}1&\beta\\\beta&\alpha\end{pmatrix}.
\]
Its determinant is again $\alpha-\beta^2$.\done

If the initial elimination pivots are unavailable one must reconsider the basis. A vanishing minor alone does not distinguish inconsistency from multiple solutions.

\subsection*{8.3\quad Changing the chart for a fixed input}

We compared three cases in rational arithmetic. Example B deliberately includes a zero depth.

\begin{center}\small\renewcommand{\arraystretch}{1.18}\setlength{\tabcolsep}{4pt}
\resizebox{\ifdim\width>\linewidth\linewidth\else\width\fi}{!}{\begin{tabular}{@{}lccccc@{}}\toprule
Case & Squared distances & $(u,v,w)$ & $(\beta,\alpha)$ & Minor & Outcome\\
\midrule
A & $(5,13,14)$ & $(1,x,y)$ & $(4/5,13/5)$ & $49/25$ & 4 ratios, 1 positive-depth pose\\
B & $(2,8,6)$ & $(x,1,y)$ & $(0,3/2)$ & $3/2$ & 4 ratios, no positive-depth pose\\
B, boundary & $(2,8,6)$ & $(1,x,y)$ & $(2,4)$ & 0 & Rank 1, augmented rank 2\\
\bottomrule\end{tabular}}\end{center}

In both successful cases the operators agreed exactly with direct cubic reduction. We verified commutativity, both equations and invertibility of multiplication by $h$. The characteristic polynomial of $T_x$ is squarefree and $T_y$ is a polynomial in $T_x$. In each case two of the four ratios are real and two are nonreal. The positive ratio in A is $[1:2:3]$.

In B the ratio $[0:1:2]$ puts the first point at the camera center and is invalid as a pose. Switching to $u=1$ moves it to the boundary and the affine resultant drops to degree three. In all three cases the right nullities through degree four are $1,3,4,4,4$, but the dimensions after reduction change from $1,2,1,0,0$ to $1,2,1,1,1$. Regularity fails and the projected system on the four-dimensional space is inconsistent. This differs from the eight commuting completions in Section 4.

\subsection*{8.4\quad Cost of symbolic computation}

\begin{center}\small\renewcommand{\arraystretch}{1.18}\setlength{\tabcolsep}{4pt}
\resizebox{\ifdim\width>\linewidth\linewidth\else\width\fi}{!}{\begin{tabular}{@{}lcccc@{}}\toprule
Method & Elimination matrix & A (ms) & B, good chart (ms) & Timed output\\
\midrule
Direct cubic & $6\times10$ & 1.629 & 1.821 & Both operators\\
Quadratic completion & $2\times6$ then effective $2\times2$ & 0.850 & 0.982 & Both operators\\
Sylvester resultant & $4\times4$ polynomial matrix & 0.919 & 1.090 & Monic quartic\\
\bottomrule\end{tabular}}\end{center}

We report median wall times for rational arithmetic on arm64 with Python 3.15.2 and SymPy 1.14.0. After one warm-up per method we cycled through the methods for 60 measurements each. Timing began after forming the equations and excluded root isolation, verification and pose recovery. The first two methods returned the same matrices. The monic resultant equaled the characteristic polynomial of $T_x$. Comparison with optimized P3P solvers and floating-point stability near the boundary remain open.

\section*{\color{ink}9\quad Minimal constraints for five-point relative pose}

In P3P the quadratic relations reduce $xy,y^2$. In calibrated five-point relative pose the monomials through degree two again give a basis. This time they are all independent, and relations constraining their products first appear at degree three.

\subsection*{9.1\quad Standard coordinates and cubic reduction}

Suppose the five linear constraints $(q'_i)^\top\mathcal E q_i=0$ on the essential matrix $\mathcal E$ from five image correspondences $q_i,q'_i$ are independent. Write $\mathcal E=xX+yY+zZ+wW$ in a basis of the kernel. We measure homogeneous degree in these four parameters. In complex projective space the essential variety has codimension three and degree ten. Its ideal is generated by the following ten cubics [10, Section 2].
\[
\det\mathcal E=0,\qquad
2\mathcal E\mathcal E^\top\mathcal E-
\operatorname{tr}(\mathcal E\mathcal E^\top)\mathcal E=0. \tag{14}
\]
Set $w=1$. Write $b=(1,x,y,z,x^2,xy,xz,y^2,yz,z^2)^\top$ and let $c$ list the ten monomials of degree exactly three. Express (14) as $Ac+Db=0$. Once the $10\times20$ coefficient matrix gives $c=-A^{-1}Db$, every variable multiple of $b$ can be reduced. This is the action matrix construction of Stewénius, Engels and Nistér [11].

\textbf{A basis for general correspondences.} If $A$ is invertible, all cubic monomials vanish at any solution on $w=0$, ruling out a projective boundary point. The projective section lies in an affine open set and is therefore finite. Five hyperplanes meet the five-dimensional variety properly, so the intersection number with multiplicities is ten. Each local intersection number is bounded above by the length of the quotient by the parameter ideal. Thus the section has length at least ten. Repeated cubic reduction shows that $b$ spans the affine quotient, so the length is ten and $b$ is a basis. In each degree $j\ge2$ of the homogeneous quotient $S$, homogenizing the elements of $b$ to degree $j$ with $w$ again gives a basis. The same reduction proves spanning, and specialization at $w=1$ proves independence.

To check nonvanishing on actual image correspondences, take $q_i=p_i$, $q'_i=p_i+(1,2,3)^\top$, with the five points
\[
(1,2,4),\quad(-2,1,3),\quad(0,-1,2),\quad(2,0,5),\quad(3,-2,4).
\]
Order the matrix entries by rows and assign $x,w,z,y$ to the free entries in increasing column order after row reduction. Rational computation gives rank five for the correspondence matrix, rank ten for $A$, and gcd one for the characteristic polynomial of $T_z$ and its derivative. With fixed pivots the coefficients are rational functions of the inputs. These conditions therefore hold on a nonempty open set of image correspondences, giving ten distinct complex projective solutions generically.

\subsection*{9.2\quad Proposition 6. Nonidentifiability from the quadratic kernel}

For five general correspondences, the degree-two kernel in standard coordinates and commutativity alone do not uniquely determine multiplication by any nonconstant affine linear form. With all pairs the projected system has size $12\times18$ and rank eight, leaving ten degrees of freedom per column.

\textit{Proof.} The Hilbert function of $S$ is $1,4,10,10,\ldots$ and $w$ is a nonzerodivisor. The degree-two matrix has size $0\times10$, so its right kernel is the whole space. The reduction is
\[
B=S/wS\simeq\mathbb C[x,y,z]/(x,y,z)^3,\qquad
(\dim B_0,\dim B_1,\dim B_2)=(1,3,6)
\]
The top four rows of each $T_i$ simply select $x_i(1,x,y,z)$. The bottom six rows are unknown. Three pairs give four rows each, so the coefficient matrix of (3) has twelve rows and eighteen columns. By Theorem 2 its nullity is the number $\binom{5}{3}=10$ of cubic monomials in three variables, giving rank $18-10=8$. The freedom across the ten columns corresponds to all 100 entries of the cubic reduction table $-A^{-1}D$.

Multiplication by any nonzero homogeneous linear form $r$ from quadrics to cubics is injective in the polynomial ring. Its dual is surjective. Under (6), the map $C_c$ of (4) thus sends the projected kernel onto the entire six-dimensional space. The projected equations leave the bottom six rows of $T_r$ undetermined.

Now impose all the original commutators. Translate ten points with invertible evaluation matrix for $b$ by a common vector $v$. Translation acts invertibly on polynomials of degree at most two, so the new evaluation matrix remains invertible. Both sets of points yield commuting multiplication matrices with identical top four rows and the same quadratic kernel. Choosing $r(v)\ne0$ changes the trace of $T_r$ by $10r(v)$. Adding a constant contributes the same multiple of the identity in both cases.\done

\subsection*{9.3\quad How many cubics determine the multiplication table?}

Proposition 6 discards all cubic constraints. We now ask how many equations from (14) must be restored. Let $F_0=\det\mathcal E$ and write the matrix on the left of the second equation as
\[
H=(2\mathcal E\mathcal E^\top-\operatorname{tr}(\mathcal E\mathcal E^\top)I_3)\mathcal E .
\]
Number the entries of $H$ in row-major order as $F_1,\ldots,F_9$. The data consist only of the coefficients of the standard equations $A_Ic+D_Ib$ indexed by $I$. A candidate reduction table $c=Rb$ uses the same row for each occurrence of a given cubic monomial in the operators $T_t(R)$ and satisfies
\[
A_I R+D_I=0,\qquad [T_s(R),T_t(R)]=0\quad(s,t\in\{x,y,z\}). \tag{15}
\]
We neither regenerate omitted equations nor test whether candidate points are physically valid poses. One equation means one polynomial row. An independent leading row imposes ten scalar constraints.

\textbf{Theorem 7 (local and global minima).} For general five-point data and general coordinates on the kernel, the minimum number of standard equations that isolate the true table locally is three. The minimum for global uniqueness is four. We take a general affine chart after fixing the standard equations.

\textbf{Proof.} Candidates in (15) correspond bijectively to length-ten quotients with basis $b$ on which the selected equations vanish. Evaluate polynomials in the commuting $T_t^\top$ on the basis vector of the constant. The entries of $b$ map to the corresponding unit vectors. The kernel of this surjection is an ideal, and the images of the cubic monomials are given by $R$. Conversely, multiplication in the quotient provides the table. Nonreduced quotients are allowed.

Near the true table, the simple eigenvalues of a separating form label the points, and commutativity gives simultaneous diagonalization. Interpolation with the evaluation matrix gives the inverse map. The local problem therefore splits into ten independent common-zero problems. With $k$ equations the local dimension is at least $10(3-k)$, so two cannot suffice. For $F_1,F_2,F_3$ on the sample in Section 9.1, substituting the multiplication matrices into the Jacobian entries gives a three-by-three block matrix of rational rank 30. In a simultaneous eigenbasis it permutes to the direct sum of the ten pointwise Jacobians. Each has rank three. This open condition gives generic local uniqueness for this particular triple.

Globally, any extra affine point $q$ permits an exchange. Replace a column of the true evaluation basis whose coefficient in $b(q)$ is nonzero. A nonzero common tangent direction $u$ at a true point $p$ also gives another quotient. The derivative $\partial_u b(p)$ has zero constant component and nonzero linear part, so it can replace an evaluation column other than the one at $p$. This removes that point and doubles $p$ along $p+\epsilon u$ with $\epsilon^2=0$. Conversely, if there are no extra points and the gradients have rank three everywhere on the support, Nakayama's lemma makes each local ring a field. The quotient of length ten is then unique.

For any standard triple, a positive-dimensional projective zero set gives extra points in a general chart. Otherwise the three cubics form a complete intersection of length 27 by Bézout's theorem. A general denominator is nonzero on its entire finite support, so there must be an extra point or a nontrivial tangent direction. These conditions hold simultaneously for the finitely many triples. Global uniqueness thus requires at least four equations.

Let $M_d(I)$ list all monomial multiples of the selected equations with multiplier degree at most $d-3$, in columns of degree at most $d$. For $I=\{1,2,3,4\}$ on the sample of Section 9.1, the 74 columns outside $b$ of the $80\times84$ matrix $M_6$ have rational rank 74. Evaluation at the ten true points bounds the full rank by 74. All these multiples vanish in any candidate quotient, forcing the reductions of all cubic monomials. Nonvanishing of the minor persists generically, proving sufficiency of four equations.\done

\textbf{An explicit exchange despite local uniqueness.} For the triple $F_1,F_2,F_3$ in the same sample, take the true point $p=(1/2,0,-1/2)$ and the point $q=(358/125,-469/500,-47/125)$ where the first row of $\mathcal E$ vanishes. Let $\lambda$ be the coefficient row of the quadratic interpolant equal to one at $p$ and zero at the other nine points. Then
\[
\lambda b(q)=\frac{105356187}{44230000},\qquad
R'=R+\frac{(c(q)-Rb(q))\lambda}{\lambda b(q)} . \tag{16}
\]
The new table $R'$ keeps nine points and exchanges $p$ for $q$. All three commutators vanish. Reduction gives zero residual for $F_0,\ldots,F_3$ and nonzero residual for $F_4,\ldots,F_9$.

\subsection*{9.4\quad Theorem 8. Classification of four-equation subsets}

For general correspondences and general kernel coordinates, 195 of the 210 four-element subsets of the ten standard cubics determine the table globally. The other 15 admit extra points. These counts classify subsets and do not estimate a success probability over inputs.

\textbf{Proof.} Row and column permutations and transposition act correspondingly on $H$ and preserve the determinant up to sign. They induce invertible coordinate permutations or exchange the two images. Their action gives nine orbits. A digit string denotes a set of indices. Write $h$ for the rank on the 36 columns of degrees four and five in $M_5$.

\begin{center}\small\renewcommand{\arraystretch}{1.18}\setlength{\tabcolsep}{4pt}
\resizebox{\ifdim\width>\linewidth\linewidth\else\width\fi}{!}{\begin{tabular}{@{}lccccc@{}}\toprule
Representative & Count & $h$ & $\operatorname{rank}M_5$ & $\operatorname{rank}M_6$ & Unique\\
\midrule
0123 & 6 & 33 & 37 & 65 & No\\
0124 & 36 & 36 & 40 & 74 & Yes\\
0126 & 36 & 36 & 40 & 74 & Yes\\
0159 & 6 & 36 & 40 & 74 & Yes\\
1234 & 36 & 36 & 40 & 74 & Yes\\
1245 & 9 & 36 & 40 & 74 & Yes\\
1246 & 36 & 36 & 40 & 74 & Yes\\
1249 & 36 & 36 & 40 & 74 & Yes\\
1269 & 9 & 34 & 38 & 66 & No\\
\bottomrule\end{tabular}}\end{center}

For the seven successful orbits the sample in Appendix B gives the lower bounds. The upper bounds are the 36 columns, the 40 rows, and $84-10=74$ by evaluation at ten points. Invertibility of evaluation on $b$ implies independence of the 74 columns outside $b$ in $M_6$. The proof of Theorem 7 gives uniqueness. Appendix B establishes the rank upper bounds for the other two orbits.

Type 0123 contains the projective five-space of matrices with first row zero, on which $H$ does not vanish identically. For type 1269 take an orthogonal matrix $O$ with $Oe_3=e_1$ and a symmetric trace-zero matrix $S$. For $\mathcal E=OS$, Cayley--Hamilton gives
\[
H=O(2S^3-\operatorname{tr}(S^2)S)=2\det(S)O .
\]
The four specified entries vanish. The parameters $O$ and $[S]$ have dimensions one and four. For invertible $S$, the class $[H]$ determines $[O]$, after which $[\mathcal E]$ determines $[S]$. The image closure has dimension five and its general point is invertible.

The projective three-space arising from images varies dominantly. Consider the map sending five rank-one matrices to their span. At each point the tangent space to the rank-one cone has dimension five. The other four points span the quotient by that tangent space on a nonempty open set because rank-one matrices span the ambient matrix space. Irreducibility of the product makes all five conditions simultaneous. Each generator can therefore move independently in any direction modulo the span. The differential to the Grassmannian is surjective, giving dominance, also after taking orthogonal complements. A general projective three-space meets each five-dimensional locus and avoids its exceptional subsets of dimension at most four. The extra point lies in a general affine chart, so the exchange in Theorem 7 destroys uniqueness.\done

\subsection*{9.5\quad A degree bound for linear elimination and staged recovery}

Measure degree by the representation in multiples of the four original equations. Projection onto the quartic and quintic columns gives, for every orbit,
\[
\dim\bigl(\operatorname{row} M_5(I)\cap \mathbb C[x,y,z]_{\le3}\bigr)
=\operatorname{rank} M_5(I)-h=4 . \tag{17}
\]
Thus linear combinations through degree five yield only the original four relations in degrees up to three. Even one nonconstant affine linear form requires six independent leading terms from multiplying its linear part by the six quadratic monomials. The full table requires ten directions, at least six beyond (17). General coordinates matter. Before the change of coordinates in Appendix B, the sample of Section 9.1 gives $h=35$ and full row rank 40 for subset 0178.

For the successful subsets, degree six suffices. The staged procedure in Appendix B generates the six missing directions without storing columns for sextic monomials. The lower bound applies to linear combinations of multiples. It does not cover direct nonlinear use of commutativity or other parameterizations.

\subsection*{9.6\quad Comparison with P3P and scope of the obstruction}

\begin{center}\small\renewcommand{\arraystretch}{1.18}\setlength{\tabcolsep}{4pt}
\resizebox{\ifdim\width>\linewidth\linewidth\else\width\fi}{!}{\begin{tabular}{@{}lcccc@{}}\toprule
Problem & Degree-two matrix & Nullity & Missing rows $m$ & Projected rank / columns\\
\midrule
P3P under Proposition 5 & $2\times6$ & 4 & 1 & 2 / 2\\
Five-point relative pose & $0\times10$ & 10 & 6 & 8 / 18\\
\bottomrule\end{tabular}}\end{center}

In both examples the degree-two nullity equals the solution count. In P3P the quadratic relations determine a perfect pairing. In the five-point problem the Hilbert function of the reduction stays the same in any affine chart containing every point. The translated points need not satisfy the same equations (14). Proposition 6 concerns only completion from the quadratic kernel and commutativity without reintroducing the coefficients of (14). It gives no degree lower bound for other parameterizations or algorithms exploiting the structure of the input matrices.

\clearpage
\section*{\color{ink}10\quad Conclusions and limitations}

Lowering the degree by one leaves some basis products unknown. The kernel of the elimination matrix also supplies the upper-right blocks that would ordinarily be unknown in a commuting extension. This permits a single linear kernel test for which forms have identifiable multiplication operators. For a standard grading and all variable pairs, minimal relations of the Artinian reduction in the next degree account for the remaining freedom.

Two kinds of failure require different remedies. In the P3P boundary example the chosen linear form is not regular, and no commuting solution exists in the prescribed dimension. Changing the chart restores regularity. For the nine points associated with a triangle, eight genuine commuting completions share an operator that cannot separate the points. An additional relation resolves the ambiguity. For five-point relative pose, four suitably chosen cubics determine the table uniquely. Yet linear elimination from those four requires representation degree six. Reducing the number of input equations and lowering the elimination degree are distinct objectives.

The six-line theorem assumes the determinant representation and geometric hypothesis in Section 5.1 and applies to the full matrices in exact arithmetic. Stability under numerical compression and end-to-end comparisons with specialized solvers require further tests. A remaining theoretical question is when imposing the lower blocks of the commutators restores uniqueness if the projected linear system has a nontrivial kernel.

\section*{\color{ink}Formal verification in Lean}

For Theorems 1 and 2 and Proposition 3, the Lean formalization proves the kernel criterion for identification, the relation between the remaining degrees of freedom and minimal generators, and the component count for monomial ideals. For Proposition 5 it proves that, in a chart admitting the prescribed pivot, the completion minor is nonzero exactly when there is no common projective root on the boundary.

For Theorem 4, the formalization works over $\mathbb C$ with generic image data and a generic cut. It incorporates a proof of the correspondence between the 114 solutions and reconstructions assumed in Section 5.1. For both decompositions, the right kernels in degrees five and six have dimensions 113 and 114. The finite-field certificates in Appendix A give rank lower bounds. Evaluation gives the upper bounds. The proof of the perfect pairing uses regular cuts and multiplication into the top degree of this particular ring.

For the five-point problem, Lean verifies non-identifiability in Proposition 6, the local and global minima of three and four equations in Theorem 7, and uniqueness for 195 of the 210 selections in Theorem 8. The degree bound from (17) concerns linear combinations of multiples of the original equations. For all 195 successful selections the staged procedure in Appendix B recovers the true table. The formalization excludes timings, floating-point stability and the operation counts in Appendix B.3.

\noindent The \href{https://github.com/satoof2/low-degree-elimination}{low-degree-elimination repository} gives the sources and verification instructions. The \href{https://github.com/satoof2/low-degree-elimination/tree/96e023aae65c20f1c4241b606e4992ea4fbc7897}{formalization accompanying this paper} uses Lean 4.36.0 and mathlib v4.36.0.

\clearpage
\section*{\color{ink}References}

{\small\hangindent=2em\noindent [1] B. Mourrain, S. Telen, M. Van Barel. \href{https://arxiv.org/abs/1803.07974}{Truncated Normal Forms for Solving Polynomial Systems: Generalized and Efficient Algorithms}. arXiv:1803.07974, 2018.\par}

{\small\hangindent=2em\noindent [2] B. Mourrain, P. Trébuchet. \href{https://arxiv.org/abs/0812.0067}{Stable Normal Forms for Polynomial System Solving}. arXiv:0812.0067, 2008.\par}

{\small\hangindent=2em\noindent [3] M. Kreuzer, L. Robbiano. \href{https://arxiv.org/abs/0710.2641}{Deformations of Border Bases}. arXiv:0710.2641, 2007.\par}

{\small\hangindent=2em\noindent [4] P. Koiran. \href{https://arxiv.org/abs/2401.01302}{On the Uniqueness and Computation of Commuting Extensions}. arXiv:2401.01302, 2024.\par}

{\small\hangindent=2em\noindent [5] M. Laurent, B. Mourrain. \href{https://arxiv.org/abs/0812.2563}{A Sparse Flat Extension Theorem for Moment Matrices}. arXiv:0812.2563, 2008.\par}

{\small\hangindent=2em\noindent [6] A. Bernardi, J. Jelisiejew, O. Reig Fité. \href{https://arxiv.org/abs/2606.30600}{Hankel and Multiplication Tensor Completions for Cactus Rank}. arXiv:2606.30600, 2026.\par}

{\small\hangindent=2em\noindent [7] K. Kiehn, A. Ahlbäck, K. Kohn. \href{https://arxiv.org/pdf/2503.04351v2#page=24}{PLMP – Point-Line Minimal Problems for Projective SfM}. ICCV, 2025.\par}

{\small\hangindent=2em\noindent [8] M. Persson, K. Nordberg. \href{https://openaccess.thecvf.com/content_ECCV_2018/papers/Mikael_Persson_Lambda_Twist_An_ECCV_2018_paper.pdf}{Lambda Twist: An Accurate Fast Robust Perspective Three Point (P3P) Solver}. ECCV, 2018.\par}

{\small\hangindent=2em\noindent [9] Y. Ding et al. \href{https://openaccess.thecvf.com/content/CVPR2023/papers/Ding_Revisiting_the_P3P_Problem_CVPR_2023_paper.pdf}{Revisiting the P3P Problem}. CVPR, 2023.\par}

{\small\hangindent=2em\noindent [10] G. Fløystad, J. Kileel, G. Ottaviani. \href{https://arxiv.org/abs/1604.04372}{The Chow Form of the Essential Variety in Computer Vision}. arXiv:1604.04372, 2016.\par}

{\small\hangindent=2em\noindent [11] H. Stewénius, C. Engels, D. Nistér. \href{https://doi.org/10.1016/j.isprsjprs.2006.03.005}{Recent Developments on Direct Relative Orientation}. ISPRS Journal of Photogrammetry and Remote Sensing, 2006.\par}

\clearpage
\section*{\color{ink}Appendix A\quad Reproducing the finite-field ranks}

We used the prime field $\mathbf F_{10009}$ for the checks in Section 5. The following Python code generates sixteen views. Each view contains six image lines represented by three-component covectors.

\begingroup\footnotesize\begin{verbatim}
from random import Random
r = Random(1)
views = [[[r.randrange(10009) for _ in range(3)]
          for _ in range(6)] for _ in range(16)]
\end{verbatim}\endgroup

\textbf{Image rows.} For each view, stack $h_i^\top\otimes b_i^\top,h_i^\top\otimes c_i^\top$ in this order for the world-line bases $b_i,c_i$ and evaluate the determinant of order twelve. For each matching, order its edges lexicographically. Assign coordinate planes $01,02,03$ in order to the smaller endpoints and complementary planes $23,13,12$ to the larger endpoints. Order the basis of each plane by increasing index. Let $U,V$ be the determinants before and after interchanging the planes assigned to the endpoints of the first edge. The coefficient of the matching product is $-(U+V)/2$. Indeed, only that matching product is nonzero, its value is $-1$, and the swap changes the sign of the volume. The volume coefficient is the determinant for planes $01,02,03,12,13,23$ assigned in order to the six vertices, plus the coefficient of matching $(05,14,23)$.

\textbf{Coordinates and minors.} The sixteen rows have determinant 6232. In the first nine rows let $A_0$ be the first nine columns and $A_1$ the rest. Then $\det A_0=3616$. Form $K$ by stacking $-A_0^{-1}A_1$ above the identity of size seven. Order triangle pairs lexicographically by their edge tuples. For each pair, list its six crossing forms in matching index order and append the first coordinate form giving independence. Solve the system with these seven rows and the seventh unit vector as right-hand side to obtain $v_\tau$. Index quadratic monomials from zero in lexicographic order of weakly increasing index pairs. Columns $0,1,2,3,4,5,7,9,13,14$ of the evaluation matrix at the ten points give determinant 8588 up to sign.

\textbf{Elimination matrices.} For products with the same edge multiset, choose the lexicographically first weakly increasing tuple of matching indices. Use a basis for the kernel of the evaluation matrix to construct both decompositions in (11). The initial cubic and quartic matrices have ranks 10 and 18. Multiply by all monomials of the required degree and row-reduce over the finite field to obtain rank 349 at degree five and 810 at degree six. No coordinates of reconstructed solutions are needed.
\clearpage
\small\linespread{1.09}\selectfont\setlength{\parskip}{1pt}
\section*{\color{ink}Appendix B\quad Rank checks and staged elimination for five points}

\subsection*{B.1\quad Rational sample and rank bounds}

Substitute the following four forms for the old coordinates $(x,y,z,w)$ of the sample in Section 9.1, then set $w=1$. The change of coordinates has determinant 148.
\[
(2x+y+3z-2w,\quad x-2y+z+w,\quad 3x+y-z+3w,\quad x+2y+4z+w).
\]
Rational row reduction of $M_5,M_6$ for each representative gives the table in Section 9.4. Nonzero minors give generic lower bounds. For the two unsuccessful orbits the following identities supply the upper bounds.

For 0123 the first row of $H\operatorname{adj}(\mathcal E)=F_0(2\mathcal E\mathcal E^\top-\operatorname{tr}(\mathcal E\mathcal E^\top)I_3)$ gives three syzygies with quadratic coefficients. For 1269 temporarily denote the entries of $\mathcal E$ in row-major order by $a,b,c,d,e,f,g,h,i$. Each row below annihilates $(F_1,F_2,F_6,F_9)^\top$ identically.
\[
\begin{pmatrix}
-bc-ef-hi & ac+df+gi & -ae+bd & -ah+bg\\
di-fg & ei-fh & -ag-bh-ci & ad+be+cf
\end{pmatrix}.
\]
The coefficient vectors retain ranks three and two on the sample, bounding the ranks of the 40-row $M_5$ by 37 and 38. Multiply these syzygies by $1,x,y,z$ and add the six relations $F_j e_i-F_i e_j$. Expanding each coefficient through degree three gives ranks 15 and 14, bounding the ranks of the 80-row $M_6$ by 65 and 66. Independence is open. The four original rows vanish on the high-degree columns, so $h\le\operatorname{rank}M_5-4$.

\subsection*{B.2\quad Recovery from the coefficients of four cubics}

The input is the $4\times20$ coefficient matrix of the selected cubics. In each six-column group below, subscripts $a,b$ indicate the first and last three columns. An unsubscripted $b$ denotes the basis of Section 9.1.
\[
P=(x^3,x^2y,xy^2,y^3),\quad Q=z(x^2,xy,xz,y^2,yz,z^2),\quad L=zQ,\quad T=zL .
\]

\textbf{Step 1.} Normalize the left block of $P\mid Q,b$ to the identity, calling the rows $U_1,\ldots,U_4$. Eliminate $z^jP$ with $z^jU$ in order $j=2,1,0$. Each substitution lowers the combined degree in $x,y$.

\textbf{Step 2.} Cancel leading terms in $yU_i-xU_{i+1}$ for $i=1,2,3$ and reduce the remaining $z^jP$. Solve on the left of $L_a\mid L_b,Q,b$, obtaining three rows $A$. The representation degree so far is four.

\textbf{Step 3.} Reduce $xA,yA$ by $z^jU,zA,A$ in that order. Solve the first three rows on $T_b\mid L_b,Q,b$ to obtain $W$, then eliminate $T_b$ from the last three rows. Solve the remainder on $L_b\mid Q,b$ to obtain $N$. The rows of $N$ are quartics whose representations in the original equations use degree five.

\textbf{Step 4.} Reduce $xN,yN$ by $z^jU,zA,W,A,N$ in that order. Solving the six rows on $Q\mid b$ gives $T_z$. Back-substitution into $U$ recovers the full table. No $zN$ is needed. Only the generation of these six directions uses degree six. They are combinations of multiples, not six individual rows selected from the original matrix.

Successive solves have sizes $4\times20,3\times22,3\times22,3\times19,6\times16$. For all seven successful representatives we verified invertible pivots and zero coefficients outside the indicated columns. After recovery we checked zero residuals for all ten equations, commutation of all three pairs, and a squarefree characteristic polynomial for $T_z$. The same pivots work generically. Row and column permutations and transposition transfer the procedure to the remaining members of each orbit.

\subsection*{B.3\quad Input size and arithmetic cost}

For $n$ pivots and $k$ right-hand sides we count $\sum_{i=0}^{n-1}i(i+k)+kn(n-1)/2$ multiply-subtract pairs. The standard $10\times20$ solve costs 1,185 pairs. Staged recovery costs 900 for the solves, 1,728 for reduction by $P$, 855 for intermediate reductions, 1,048 for the final reductions, 240 for back-substitution and 51 for forming differences, totaling 4,822. Reduction counts nonzero rule entries for nonzero elimination coefficients, including unit updates. Recovering only $T_z$ saves the 240 back-substitution updates.

The input shrinks from 200 coefficients to 80, but the estimated work for the full table increases by a factor of about 4.1. The count excludes coefficient generation, divisions, pivot selection, memory operations and eigendecomposition. The dimensions describe individual solves only. They imply no bound on total workspace, elapsed time, numerical stability or optimality among algorithms.
\end{document}